\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,top=24mm,bottom=25mm,left=27mm,right=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{link}{HTML}{174C61}
\usepackage[unicode,hypertexnames=false,bookmarksopen=false]{hyperref}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
pdfauthor={Zhennuo Xiang},pdftitle={Worst-Case Initial States for Operator Products}}
\newcommand{\R}{\mathbb R}
\newcommand{\op}{\mathcal L}
\newcommand{\ko}{\mathcal K}
\newcommand{\W}{\mathcal W}
\newcommand{\id}{I}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\spn}{\operatorname{span}}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\dd}{\,d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\begin{document}
\begin{center}
{\LARGE\bfseries Worst-Case Initial States for Operator Products\par}
\vspace{.65em}
{\large Zhennuo Xiang\par}
\vspace{.25em}
{\small Central University of Finance and Economics\quad \href{mailto:zhennuoxiang@gmail.com}{\texttt{zhennuoxiang@gmail.com}}\par}
\end{center}
\begin{abstract}
Fix a nonzero continuous linear functional $f$ on an infinite-dimensional reflexive real Banach space. Given finitely many operators, we ask whether one initial state $x$ in the closed unit ball maximizes the supremum of $|f(Tx)|$ over all finite products $T$, including the identity. Assume that the products are relatively weakly compact in the Banach space of operators and relatively compact in norm modulo compact operators. Attainment for every such family is equivalent to the absence of a decomposition into two infinite-dimensional summands. For families of projections the threshold is three summands. The same criteria characterize relative norm compactness of every such product family. When the corresponding decomposition exists, the smallest counterexamples have two operators or three projections, respectively.
\end{abstract}
\noindent{\small\textbf{Keywords}\quad Operator semigroups, norm attainment, direct sums, projection products, Calkin algebras.\par}
\noindent{\small\textbf{2020 Mathematics Subject Classification}\quad Primary 47D03. Secondary 46B03, 47A30, 47B07.\par}

\section{The initial-state problem}\label{intro}
Let $G$ be a finite set of bounded operators on a real Banach space $E$.
At each step we can apply any one member of $G$. A functional $f\in E^*$ measures the resulting state.
For a fixed product $T$, reflexivity of $E$ gives an initial state in the closed unit ball $B_E$ that maximizes $\abs{f(Tx)}$.
What if the length and order of the product may also vary?
Can we fix one initial state and approach the global supremum by varying only the product?

Write $\op(E)$ for the Banach algebra of bounded operators on $E$, $\ko(E)$ for its ideal of compact operators and $\pi$ for the quotient map onto $\op(E)/\ko(E)$. Let $\W(G)$ consist of $\id$ and all nonempty finite products from $G$.
For bounded $\W(G)$ put
\begin{equation}\label{peak}
 F_{G,f}(x)=\sup_{T\in\W(G)}|f(Tx)|,\qquad
 V_{G,f}=\sup_{x\in B_E} F_{G,f}(x)=\sup_{T\in\W(G)}\norm{T^*f}.
\end{equation}
The last equality follows by taking the supremum over $B_E\times\W(G)$ in the two orders.
A \emph{worst-case initial state} is an $x\in B_E$ with $F_{G,f}(x)=V_{G,f}$.
Equivalently, the operator $x\mapsto (f(Tx))_{T\in\W(G)}$ into $\ell_\infty(\W(G))$ attains its norm on $B_E$.
The product may depend on the desired accuracy.

We call $G$ \emph{admissible} if
\begin{enumerate}
\item[(i)] $\W(G)$ is relatively compact for $\sigma(\op(E),\op(E)^*)$,
\item[(ii)] $\pi(\W(G))$ is relatively compact in the quotient norm.
\end{enumerate}
Condition (i) implies boundedness by uniform boundedness. It uses the Banach-space weak topology on $\op(E)$.
For example, the projections onto the first $n$ coordinates of $\ell_2$ converge strongly to $\id$ and all have zero quotient image. No subnet can converge weakly in $\op(\ell_2)$, since the only possible limit is $\id$ and $\pi(\id)\ne0$.

By a decomposition into $k$ summands we mean a topological direct sum of $k$ closed infinite-dimensional subspaces. A projection is any bounded idempotent.

For instance, on $\ell_2(\R)$ let $T$ send $(s,t)$ in the first two coordinates to $(s+t/2,t/2)$ and fix the other coordinates. Take $G=\{T\}$ and $f(x)=x_1$. The powers converge in norm and $f(T^n x)=x_1+(1-2^{-n})x_2$. Hence $(1,1,0,\ldots)/\sqrt2$ is a worst-case initial state with value $\sqrt2$, but $\norm{(T^n)^*f}=\sqrt{1+(1-2^{-n})^2}<\sqrt2$ for every finite $n$.
\newpage
\begin{thm}\label{main}
Let $E$ be an infinite-dimensional reflexive real Banach space and fix $0\ne f\in E^*$. In each row of the table the following four assertions are equivalent.
\begin{center}
\normalfont
\begin{tabular}{@{}lcl@{}}
\toprule
Allowed generators & $k$ & Test families\\
\midrule
All bounded operators & $2$ & A projection and one operator\\
Projections & $3$ & Three projections\\
\bottomrule
\end{tabular}
\end{center}
\begin{enumerate}
\item[(a)] $E$ has no decomposition into $k$ summands.
\item[(b)] For every finite admissible family of the allowed type, $\W(G)$ is relatively compact in operator norm.
\item[(c)] Every such family has a worst-case initial state for $f$.
\item[(d)] The assertion in \textup{(c)} holds for the test families for which \textup{(i)} holds and $\pi(\W(G))$ is finite.
\end{enumerate}
If \textup{(a)} fails, the least cardinality of a finite admissible family of the allowed type for which \textup{(c)} fails is $k$.
\end{thm}

The functional is fixed before the family is chosen. The maximizing state may depend on both.
The equivalence of (b) and (c) concerns universal assertions about $E$.
For a single family, (b) implies attainment by a compactness argument. Indeed, maximize $\norm{T^*f}$ on the norm closure of $\W(G)$, at $T_0$ say. Choose $x\in B_E$ maximizing $\abs{f(T_0x)}$ by weak compactness. Approximation of $T_0$ by products gives \eqref{peak} at $x$. This proves (b)$\Rightarrow$(c), and (c)$\Rightarrow$(d) is immediate.

\begin{cor}\label{global}
If $\op(E)$ is reflexive, condition \textup{(i)} may throughout be replaced by boundedness of $\W(G)$. If the Calkin algebra $\op(E)/\ko(E)$ is finite-dimensional, condition \textup{(ii)} is automatic under \textup{(i)}.
\end{cor}
\begin{proof}
Bounded sets in a reflexive space are relatively weakly compact. Also $E$ embeds isometrically as a closed subspace of $\op(E)$ via $x\mapsto (u\mapsto g(u)x)$ for any $g\in E^*$ of norm one. The second assertion follows from boundedness of the quotient map.
\end{proof}

\subsection*{Background and proof strategy}
The question grew out of work on spaces where every bounded endomorphism attains its norm \cite{LLS,X}. In that problem one fixes an endomorphism and maximizes its output norm. Here a prescribed scalar observation is tested against an entire semigroup. The distinction between two and three summands connects this question with the study of finite decompositions \cite{F}. Ferenczi's hereditary condition controls direct sums inside subspaces, whereas (a) concerns decompositions of $E$ itself.

M.~Lin \cite{L} proved relative norm compactness of individual vector orbits for power-bounded operators of scalar-plus-compact-power type on reflexive spaces. Dobrick and Gl\"uck \cite{DG} studied convergence in operator norm through compactness at infinity for semigroups with commutative time parameter. In the theory of projection products, Kopeck\'a \cite{K} studied divergence along prescribed infinite products of orthogonal projections. Our object is the set of all finite products, with the operator norm as the target topology.

Two classical methods enter the proof. The first is the use of minimal ideals in compact semigroups, familiar from the Jacobs--de Leeuw--Glicksberg decomposition \cite[Chapter~16]{EFHN}. The second is the comparison of products with their images modulo compact operators \cite{KST,ST}. For example, \cite[Proposition~2.3]{KST} gives precompactness in the quotient from boundedness there and a strict bound on a joint radius defined by a measure of noncompactness. Here we start with compactness in the quotient and seek compactness upstairs.

Section~\ref{lift} lifts compactness by counting the steps of a product that cannot be reversed in the quotient with the prescribed endpoints. The other steps are controlled by compact groups. Section~\ref{counter} constructs the two failures of attainment. A compact shift and a projection turn the observation after each update into a convex combination. This controls every order of multiplication and still permits arbitrarily accurate approximation of a sequence of functionals. Section~\ref{sharp} proves minimality and gives a space on which the two criteria differ.

\section{Lifting compactness from the quotient}\label{lift}
We prove (a)$\Rightarrow$(b). This direction holds for every infinite-dimensional real Banach space under (i) and (ii).

Let $S$ be the weak closure of $\W(G)$ in $\op(E)$. Multiplication by a fixed operator on either side is weakly continuous. Taking first one closure and then the other shows that $S$ is a compact Hausdorff semigroup with separately continuous multiplication. Write $q=\pi|_S$. The norm closure of $\pi(\W(G))$ is compact, so it is weakly closed and its weak and norm topologies coincide. Weak continuity of the linear quotient map therefore implies that $q$ is continuous from $S$ into the normed quotient. Finally, $S$ lies in the norm-closed linear span of the countable set $\W(G)$, since that subspace is weakly closed by Hahn--Banach. Thus $S$ is norm separable. Fix $M\ge1$ with $\norm{s}\le M$ for $s\in S$.

We record two facts for a nonempty compact subsemigroup $H$ of $S$. First, $H$ contains an idempotent. By the finite intersection property and Zorn's lemma, choose a minimal nonempty compact subsemigroup $D$ of $H$. For $a\in D$, the subsemigroup $Da$ equals $D$ by minimality. Then $\{x\in D:xa=a\}$ is also a nonempty compact subsemigroup, hence equals $D$. In particular $a^2=a$.
Second, the same chain argument gives a minimal nonempty compact left ideal $J$ of $H$. It is a semigroup. For an idempotent $e\in J$ we have
\begin{equation}\label{minleft}
 Hxe=J\quad (x\in H),
\end{equation}
since $Hxe$ is a nonempty compact left ideal contained in $J$.

\subsection{Which steps can be reversed?}
For idempotents $p,r\in S$ write $x:p\leftarrow r$ if $x\in S$ and $px=x=xr$. We call such an $x$ \emph{reversible} for these endpoints if some $y\in S$ satisfies
\begin{equation}\label{rev}
 q(xy)=q(p),\qquad q(yx)=q(r).
\end{equation}
We may replace $y$ by $ryp$. Reversibility is preserved by composition, using the candidate inverses in reverse order.

Let $V$ be a finite set of idempotents of $S$ such that each $p\in V$ satisfies
\begin{equation}\label{atom}
 q(p)\ne0,\qquad d\in pSp,\ d^2=d\ \Longrightarrow\ q(d)\in\{0,q(p)\}.
\end{equation}
Choose $L\subset S$ with $\dim\spn L<\infty$ and $q(L)$ finite. An edge is an $x:p\leftarrow r$ with $p,r\in V$ and $x\in L$, together with its endpoints. A path is a composable string of edges. Its value is their product in order of action, the first edge on the right. The empty path at $p$ has value $p$. We use the same symbol for a path and its value.

\begin{lem}\label{decay}
There are $k\ge1$ and $C>0$ such that, for every integer $a\ge0$, any path $x$ containing at least $ak$ nonreversible edges satisfies
$\norm{q(x)}\le C2^{-a}$.
\end{lem}
\begin{proof}
Suppose $x:p\leftarrow r$ and $u,b\in S$ satisfy
$q(ru)=q(u)\ne0$ and $q(bxu)=q(u)$. We first show that $x$ is reversible. The set
\[
 \{v\in rSr:q(vu)=q(u),\ q(v)\in q(S)q(x)\}
\]
contains $rbxr$. It is closed since $q$ is continuous and $q(S)q(x)$ is compact. It is closed under multiplication, since a product still fixes $q(u)$ and its right factor has symbol in $q(S)q(x)$. An idempotent $d$ in this set has $q(d)\ne0$, so $q(d)=q(r)$ by \eqref{atom}. Write $q(d)=q(cx)$ and put $y=rcp$. Then $q(yx)=q(r)$. Thus $q(xy)$ is idempotent and $q(xyx)=q(x)\ne0$. The nonempty compact semigroup
$\{z\in pSp:q(z)=q(xy)\}$ contains an idempotent. Applying \eqref{atom} at $p$ yields $q(xy)=q(p)$.

Fix $\eta>0$. For a nonreversible edge $x:p\leftarrow r$ it follows that
\[
 \norm{q(b)q(x)q(u)-q(u)}\ge\delta
 \quad\text{if }u,b\in S,\ q(ru)=q(u),\ \norm{q(u)}\ge\eta
\]
for some $\delta>0$ independent of the edge. Indeed, the pairs $(u,b)$ form a compact set, the expression is continuous and positive, and only finitely many triples $(p,r,q(x))$ occur. Empty constraint sets can be discarded.

Take $C\ge1$ bounding the norms in $q(S)$. If a path has quotient norm at least $1/2$, the prefix just before each nonreversible edge has quotient norm at least $1/(2C)$, by factoring off the rest of the path. Use this number for $\eta$. For any two marked prefixes, the later one has the form $bxu$ where $u$ is the earlier prefix and $x$ its next edge. Their images are $\delta$ apart. The compact set $q(S)$ has a uniform bound on the size of such separated sets. Choose $k$ larger than that bound. Every path with at least $k$ nonreversible edges now has quotient norm less than $1/2$. Cut off $a$ successive pieces with $k$ such edges each and bound the remaining factor by $C$.
\end{proof}

\subsection{Groups at the vertices}
We need the finite-dimensional part of the compact group argument in a form that also applies to a corner algebra. For the relation with finite-spectrum representations see \cite[Theorem~3.10]{Ch}. We give a real-variable proof.

\begin{lem}\label{group}
Let $H\subset S$ be weakly closed and a group under composition, with identity $e$ possibly different from $\id$. Then $H$ is norm compact and $\spn H$ is finite-dimensional.
\end{lem}
\begin{proof}
Cover $H$ by countably many norm-closed balls of radius $\epsilon/(4M)$, using norm separability. The balls are weakly closed. By the Baire theorem for compact Hausdorff spaces, some ball contains a nonempty relatively weakly open part of $H$. Given any $x\in H$, left translation carries this part to a neighborhood of $x$ by sending a chosen $y$ in it to $x$ via $xy^{-1}$. This translation is a weak homeomorphism and increases norm distances by a factor at most $M$. The resulting neighborhood has norm diameter less than $\epsilon$. Hence the identity from weak to norm topology on $H$ is continuous. In norm, multiplication is continuous and inversion is continuous by its closed graph and compactness.

Use Haar probability on the norm compact group $H$. For $\ell\in\op(E)^*$ put $F(g)=\ell(g)$. If $\norm{h-e}\le 1/4$, let $U F(g)=F(hg)$ and $D=U-\id$ on $L_2(H)$. The operator $U$ is orthogonal and $D^*=-U^{-1}D$. Thus
\[
 \norm{D F}_2^2\le \norm{F}_2\norm{D^2F}_2,\qquad
 \norm{D^nF}_2\le M\norm{\ell}\,4^{-n}.
\]
Indeed $D^nF(g)=\ell((h-e)^ng)$ for $n\ge1$. Applying the first inequality to successive differences gives $\norm{DF}_2\le\norm{F}_2/4$. Otherwise the ratios of successive norms would be nondecreasing and strictly greater than $1/4$, in contradiction to the second inequality.

Take a continuous $w\ge0$ of integral one supported where $\norm{h-e}\le1/4$, by normalizing $(1/4-\norm{h-e})_+$. Every nonempty open set has positive Haar measure, since finitely many translates cover $H$. For
\[
 CF(g)=\int_H w(h)F(hg)\dd h=\int_H w(yg^{-1})F(y)\dd y
\]
we have $\norm{CF-F}_2\le\norm{F}_2/4$ by Jensen's inequality and Fubini's theorem. Compactness gives finitely many $t_j\in H$ such that for every $g$ some $j$ satisfies
$\sup_y\abs{w(yg^{-1})-w(yt_j^{-1})}\le1/4$.
If $\ell$ annihilates the finitely many Bochner integrals $\int_H w(h)ht_j\dd h$, then $CF(t_j)=0$ for all $j$. Hence $\norm{CF}_\infty\le\norm{F}_2/4$ by Cauchy--Schwarz. The two estimates force $\norm{F}_2=0$, so $F=0$ everywhere by continuity. Hahn--Banach separation now puts $H$ in the span of those integrals.
\end{proof}

For each $p\in V$, apply \eqref{minleft} in $H_p=\{x\in pSp:q(x)=q(p)\}$, which contains $p$, and denote the resulting idempotent by $e_p$. Put $d_p=p-e_p$. Then $d_p$ is a compact idempotent, hence has finite rank. Indeed, it acts as the identity on its closed range.

\begin{lem}\label{compression}
All the operators $e_p x e_r$ for reversible $x:p\leftarrow r$, over $p,r\in V$, lie in one finite-dimensional subspace.
\end{lem}
\begin{proof}
Write $z=e_p x e_r$ and compress a candidate inverse to $y=e_r y e_p$, keeping \eqref{rev}. Since $yz\in H_r$ and $yze_r=yz$, equation \eqref{minleft} gives $w\in H_r$ with $wyz=e_r$. Thus $v=e_r w e_r y$ satisfies $vz=e_r$ and $q(v)=q(y)$. The same argument for $v$ gives $t$ with $tv=e_p$. Then $t=tvz=z$, so $zv=e_p$.

Consequently, at each $p$ all reversible elements of $e_pSe_p$ form a group with identity $e_p$. It is weakly closed. Indeed the corner is closed and the existence of an inverse in \eqref{rev} is a closed condition, by projecting a closed subset of the compact product $e_pSe_p\times q(S)$ onto its first factor. Lemma~\ref{group} applies. For each pair $(p,r)$ admitting a reversible compression fix one, say $z_0$, with inverse $v_0$. Every other such $z$ satisfies $z=(zv_0)z_0$ with $zv_0$ in the group at $p$. There are finitely many pairs.
\end{proof}

\begin{lem}\label{layer}
For each $m\ge0$ the values of all paths with exactly $m$ nonreversible edges span a finite-dimensional space.
\end{lem}
\begin{proof}
Let $C$ be the space given by Lemma~\ref{compression}, $F=\spn L$ and
\[
 U=\spn\{d_p A d_r:p,r\in V,\ A\in\op(E)\}.
\]
For each pair the last operators factor through a linear map from $\ran d_r$ to $\ran d_p$, so $U$ is finite-dimensional. For subspaces juxtaposition denotes the span of products.

Suppose first that every edge of $x:p\leftarrow r$ is reversible. Then $e_p x e_r\in C$ and $d_p x d_r\in U$. To see that $d_p x e_r\in UFC$, expand each intermediate vertex $i=e_i+d_i$ from left to right, stopping each term at the first $e_i$. With an edge $a:j\leftarrow i$ at that step the term is
\[
 (d_p A d_j)\,a\,(e_i B e_r),
\]
where $A$ includes the preceding factors and $B$ is the remaining path. At the first edge use $d_p=d_p^2$, and at the final vertex use $d_r e_r=0$. The last factor belongs to $C$ because the remaining path is reversible. The empty path has zero mixed terms. Expansion from the other end gives $e_p x d_r\in CFU$. Thus $x\in C+UFC+CFU+U$.
Cutting any path at its $m$ nonreversible edges now puts it in a product of $m+1$ copies of this finite-dimensional space alternating with $m$ copies of $F$.
\end{proof}

\subsection{Two compact factors}
\begin{lem}\label{sand}
If $K,H\in\ko(E)$ and $\mathcal B\subset\op(E)$ is bounded, then $K\mathcal B H$ is relatively norm compact.
\end{lem}
\begin{proof}
The maps $KT$, $T\in\mathcal B$, are uniformly Lipschitz on the compact set $\overline{H(B_E)}$. At each point their values form a relatively compact set, by compactness of $K$. Arzel\`a--Ascoli gives relative compactness for the uniform norm on this set, which measures precisely the distances between the operators $KTH$.
\end{proof}

\begin{prop}\label{paths}
Under \eqref{atom} and the stated hypotheses on $V,L$, the set of all path values is relatively norm compact.
\end{prop}
\begin{proof}
For each fixed count of nonreversible edges, Lemma~\ref{layer} and boundedness give total boundedness. Given $\delta>0$, choose $m\ge1$ by Lemma~\ref{decay} so that a path with at least $m$ such edges has quotient norm below $\delta$. Write each path with at least $2m$ such edges as $ATB$, with exactly $m$ in each of $A$ and $B$. Use finite $\delta$-nets of this layer with centers in the layer. By the definition of the quotient norm each center is within $\delta$ of a compact operator. Hence there are finitely many possible pairs $(K,H)$ of compact operators such that, for a suitable pair,
\[
 \norm{A-K},\ \norm{B-H}\le2\delta,\qquad
 \norm{ATB-KTH}\le 4M(M+2\delta)\delta .
\]
This follows by subtracting and adding $KTB$. Lemma~\ref{sand} handles the sets $KSH$. There are finitely many layers with fewer than $2m$ nonreversible edges. Letting $\delta$ decrease to zero gives total boundedness of all paths. Completeness finishes the proof.
\end{proof}

\subsection{Application to the two classes of generators}
If $E$ has no two-summand decomposition, take $V=\{\id\}$ and $L=G$. Each idempotent has finite-dimensional range or finite-dimensional kernel, since its range and kernel are complementary closed subspaces. This proves \eqref{atom}, and Proposition~\ref{paths} applies.

Now suppose $E$ has no three-summand decomposition and the generators are projections. First omit the finite-rank generators. Of the remaining ones, those with finite-dimensional kernel are $\id-D_i$ with $D_i$ finite-rank projections. Their products, including $\id$, form a set $\mathcal U$ contained in
\[
 \R\id+\spn\{D_i A D_j:A\in\op(E),\ i,j\}.
\]
Indeed, expand the products and use $D_i^2=D_i$ for single factors. The space is finite-dimensional, so $\mathcal U$ is relatively norm compact. All its elements have quotient image $q(\id)$.

Take for $V$ the projections among the generators with both range and kernel infinite-dimensional. For an idempotent $d\in pSp$ the operators $d,p-d,\id-p$ are pairwise annihilating projections summing to $\id$. Since $\ran(\id-p)$ is infinite-dimensional, one of the first two has finite rank. Thus \eqref{atom} holds. Take the edges $pUr$ with $p,r\in V$ and $U\in\mathcal U$. They span a finite-dimensional space and have only finitely many quotient images. Every word containing a vertex is a path multiplied on the left and right by members of $\mathcal U$, allowing a path of length zero. Proposition~\ref{paths} and continuity of multiplication in norm apply.

Finally, a product with just one finite-rank letter splits there into that letter and two products already treated. For at least two such letters, cut at the first and last. The middle, including both letters, lies in the bounded set of products $D T D'$ with $D,D'$ from the finite-rank generators and $T\in S$. This set is relatively norm compact by Lemma~\ref{sand}. Both outside factors are as before. This completes (a)$\Rightarrow$(b).

\section{Failure for a prescribed functional}\label{counter}
We prove (d)$\Rightarrow$(a) by contraposition. Given a decomposition, we shall store a sequence of functionals $a_n$ with $\norm{a_n}\uparrow D$ and $a_n(u)\to0$ for every $u$. The main constraint is boundedness for \emph{all} products. Instead of multiplying small coordinates by large constants to recover $a_n$, we repeatedly move a scalar toward $a_n(u)$ by a small positive fraction of the remaining difference.

\subsection{Coordinates and compact maps}
Let $J_i$ be the coordinate projections of a two- or three-summand decomposition. Choose $e$ in one summand with $f(e)=1$, possible since $f\ne0$. Write $(v\otimes g)u=g(u)v$ and $H=e\otimes f$. Replace $J_i$ by $(\id-H)J_i$. Since $J_i e$ equals either $0$ or $e$, the new projections annihilate one another in both orders, annihilate $e$, and sum to $\id-H$. Each range lies in $\ker f$ and is infinite-dimensional, since only a finite-rank term was removed. Name these projections $Y,X$ or $Y,Z,X$ and write
\[
 u=se+y+x\quad\text{or}\quad u=se+y+z+x,\qquad
 s=f(u),\quad y=Yu,\quad z=Zu,\quad x=Xu,
\]
omitting $z$ in the first case. We retain the given norm.

In $\ran Y$ choose unit vectors $y_i$ and functionals $g_i\in E^*$ with $g_iY=g_i$ and $g_i(y_j)=\delta_{ij}$ for $i,j\ge0$. To do this, start with $J=Y$, choose a unit vector $y$ in its range and a norming functional $\ell$ with $\ell(y)=1$. Set $g=\ell J$ and replace $J$ by $J-y\otimes g$. This is a projection onto $\ran J\cap\ker g$ that kills $y$ and every vector in the old kernel. Induction gives both directions of biorthogonality. When needed make the same choices $z_i,h_i$ for $Z$.

For arbitrary $b_i\in E^*$, put
\begin{equation}\label{write}
 L_b=\sum_{i\ge0}d_i\,y_i\otimes b_i,\qquad d_i=\frac{2^{-i-1}}{1+\norm{b_i}} .
\end{equation}
The series converges absolutely in operator norm to a compact contraction, with $Y L_b=L_b$ and $g_i L_b=d_i b_i$. We use fresh weights for each choice of data. No uniform bound on the biorthogonal functionals is needed.

We also need unit functionals $\varphi_n=\varphi_n X$ tending pointwise to zero. First choose unit functionals $\psi_i=\psi_i X$ and norming points $u_i\in B_E$ so that $\psi_j(u_i)=0$ for $j>i$. At each step choose on $\ran X$ a nonzero functional vanishing on the span of the earlier $Xu_i$, compose with $X$ and normalize. Reflexivity gives the norming points. The resulting functionals are pairwise at least one apart. Since $E^*$ is reflexive, a subsequence converges weakly by weak sequential compactness of the unit ball. Normalize successive differences in that subsequence. The lower bound on their norms gives the required pointwise convergence.

\subsection{Waiting and updating}
With two summands, use \eqref{write} with $b_i=g_{i+1}$ to obtain $C$ with $g_i C=c_i g_{i+1}$, $0<c_i\le1$. Use one waiting operator
\[
 T(se+y+x)=se+Cy+x .
\]
With three summands, use \eqref{write} in the two ranges to obtain compact contractions $L=ZLY$ and $N=YNZ$ satisfying
\[
 h_iL=\alpha_i g_{i+1},\qquad g_iN=\beta_i h_i,\qquad 0<\alpha_i,\beta_i\le1.
\]
Set $C=NL$ and $c_i=\alpha_i\beta_i$, so again $g_i C=c_i g_{i+1}$. Use two waiting projections
\begin{equation}\label{wait}
 \begin{aligned}
 Q(se+y+z+x)&=se+(z+Ly)+x,\\
 R(se+y+z+x)&=se+(y+Nz)+x .
 \end{aligned}
\end{equation}
Here $Q$ kills the $Y$-coordinate after transferring it to $\ran Z$, and $R$ performs the reverse transfer. Applying either map twice has the same effect as applying it once.

Let $\mathcal A$ be the waiting words, including $\id$. They preserve $s$ and $x$. A vector initially in either auxiliary range stays in a single auxiliary range, with nonincreasing norm. Thus $\norm A\le M_0$ for $A\in\mathcal A$, where we may take $M_0=1+\norm H+\norm X+\norm Y+\norm Z$, omitting the last term in the two-summand case.

Put $B=f-g_0$, choose $D>\norm B M_0+\norm f$ and set
\[
 a_n=D(1-2^{-(n+1)})\varphi_n\qquad(n\ge0).
\]
Use \eqref{write} once more to form $J$ with $b_0=0$ and $b_{n+1}=f-a_n$. Define the update by
\begin{equation}\label{update}
 Uu=B(u)e+Xu,\qquad P=(\id+J)U .
\end{equation}
We have $fP=B$, $XP=X$ and $g_0P=0$. Hence $BP=B$, $UP=U$ and $P^2=P$. The generators are $\{P,T\}$ or $\{P,Q,R\}$.

\begin{lem}\label{feedback}
For every $A\in\mathcal A$ there exist $n\ge0$ and $0\le\epsilon\le1$ such that
\begin{equation}\label{step}
 B(APu)=(1-\epsilon)B(u)+\epsilon a_n(u)\qquad (u\in E).
\end{equation}
For each prescribed $n$ we can choose $A$ so that $\epsilon>0$.
\end{lem}
\begin{proof}
The auxiliary component of $Pu$ is $JUu\in\ran Y$. In the two-summand case each waiting step applies $C$. In the three-summand case $R$ fixes a vector in $\ran Y$, $Q$ transfers it to $\ran Z$ by $L$, and $R$ transfers it back by $N$. The projection $Q$ fixes vectors already in $\ran Z$. Thus the resulting auxiliary component is $C^m JUu$ or $LC^m JUu$ for some $m\ge0$. In the latter case its $g_0$-value is zero. This also holds in the former case when $m=0$. Otherwise write $m=n+1$. Then
\[
 g_0 C^{n+1}JUu
 =\Big(\prod_{i=0}^n c_i\Big)d_{n+1}(f-a_n)(Uu)
 =\epsilon_n\big(B(u)-a_n(u)\big),
 \qquad
 \epsilon_n=d_{n+1}\prod_{i=0}^n c_i .
\]
Here $a_n=a_nX$ and $XU=X$. Since $fAP=B$, subtraction gives \eqref{step}. Take $A=T^{n+1}$ or $A=(RQ)^{n+1}$ to realize $\epsilon_n>0$.
\end{proof}

\subsection{The strict bound and its sharpness}
Every generator preserves $X$ in the sense that $XW=X$ for $W\in\W(G)$. For $u\in B_E$ let
\[
 c(u)=\max\left\{\norm f,\ \norm B M_0,\ \sup_{n\ge0}|a_n(u)|\right\}<D.
\]
The strict inequality holds because each $\norm{a_n}<D$ and $a_n(u)\to0$. For a waiting word $A$ we have $\abs{f(Au)},\abs{B(Au)}\le c(u)$. Every other word is $APW$ with $A\in\mathcal A$ and $W$ containing one fewer update. Since $fAP=B$ and $a_nW=a_n$, Lemma~\ref{feedback} gives by induction
\begin{equation}\label{bound}
 \abs{f(Wu)},\ \abs{B(Wu)}\le c(u)\qquad(W\in\W(G)).
\end{equation}

For each $n$ take $u_n\in B_E$ with $a_n(u_n)=\norm{a_n}$, and choose $A$ realizing $\epsilon_n$. For $s_j=B((AP)^j u_n)$, formula \eqref{step} gives
\[
 s_j-\norm{a_n}=(1-\epsilon_n)^j\big(B(u_n)-\norm{a_n}\big).
\]
Each $s_j$ is an observation $f(P(AP)^j u_n)$. Letting $j\to\infty$ and then $n\to\infty$ yields the global supremum $D$, while \eqref{bound} gives $F_{G,f}(u)<D$ for each $u\in B_E$.

\subsection{Compactness checks for all products}
Write $v=(\id+J)e$ and $W_0=(\id+J)X$. Then $W_0 W=W_0$ for every word $W$, so
\begin{equation}\label{normal}
 APW=A\big(v\otimes(BW)+W_0\big),\qquad \norm{BW}\le D.
\end{equation}
Together with $\norm A\le M_0$ this proves uniform boundedness. Modulo compact operators $P$ has the image of $X$. The waiting operators have the images of $\id-Y$, or $\id-Y$ and $\id-Z$, respectively. These images are commuting idempotents. Multiplication by $\pi(X)$ on either side gives $\pi(X)$. Thus the quotient image of all words is finite.

The waiting words are relatively norm compact. Indeed, put $A_0=T$ or $A_0=RQ$ and $J_0=H+X$. Then $A_0J_0=J_0A_0=J_0^2=J_0$ and $A_0-J_0$ is compact. In the three-summand case its auxiliary output is $Nz+NLy$. For $j\ge0$,
\[
 A_0^{j+2}=J_0+(A_0-J_0)A_0^j(A_0-J_0).
\]
Apply Lemma~\ref{sand} to the bounded powers. In the two-projection case deleting consecutive repetitions writes every waiting word as
$B_1(RQ)^j B_2$ with $B_1\in\{\id,Q\}$ and $B_2\in\{\id,R\}$.

Finally, $D B_{E^*}$ is weakly compact. The map
\[
 (A,\ell)\longmapsto A\big(v\otimes\ell+W_0\big)
\]
from the norm closure of $\mathcal A$ times this weakly compact ball into $\op(E)$ with its weak topology is continuous. For fixed $A$ it is weakly continuous in $\ell$, being bounded affine. Changing $A$ to $A'$ costs at most $\norm{A-A'}(\norm v D+\norm{W_0})$ in norm, uniformly over the ball. By \eqref{normal} its weakly compact image contains all products with an update. Adjoining the compact closure of the waiting words proves (i). We have constructed the counterexamples required for (d)$\Rightarrow$(a).

\section{Minimal families and a separating example}\label{sharp}
\begin{prop}\label{few}
On any real Banach space, the products of a finite admissible family are relatively norm compact if the generators commute or if the family consists of two projections.
\end{prop}
\begin{proof}
First let the only generator be $T$ and let $S$ be the weak closure of its nonnegative powers. The semigroup $S$ is commutative by separate continuity and density. Choose $e$ as in \eqref{minleft} for $H=S$. Then $eS$ is a group with unit $e$. Indeed for $xe\in eS$ take $y\in S$ with $yxe=e$, so $ye$ is an inverse. The group $eS$ is compact in norm by Lemma~\ref{group}.

Given $\delta>0$, continuity of $q$ and density give $m\ge0$ with $\norm{\pi(T^m-e)}<\delta$. Choose $K\in\ko(E)$ with $\norm{T^m-e-K}<\delta$. For all $j\ge0$,
\[
 \norm{T^{2m+j}-(e+K)T^j(e+K)}\le \delta M(2M+\delta).
\]
In the expansion of the second product the terms containing $e$ belong to $eS$, $(eS)K$ or $K(eS)$, all compact. Lemma~\ref{sand} applies to $KT^jK$. The omitted initial segment is finite. Let $\delta\downarrow0$ to obtain total boundedness of the powers.

Each subsemigroup of products inherits both relative compactness conditions. For a finite commuting family, every product is a product of powers in a fixed order, hence belongs to a finite product of relatively norm compact sets. For two projections $Q,R$, apply the first part to $RQ$ and use the form $B_1(RQ)^jB_2$ from Section~\ref{counter}.
\end{proof}
Together with the attainment argument after Theorem~\ref{main}, this excludes all smaller families, including the empty one. The proof of the theorem is complete.

\begin{cor}\label{square}
Suppose $Y$ is an infinite-dimensional reflexive real Banach space on which every endomorphism is a scalar multiple of the identity plus a compact operator. Set $E=Y\oplus_\infty Y$. For each $0\ne f\in E^*$, every finite family of projections satisfying \textup{(i)} has a worst-case initial state. Some pair consisting of a projection and a bounded operator satisfies \textup{(i)}, has finite quotient image and has no such state.
\end{cor}
\begin{proof}
The four blocks of an operator on $E$ are scalar modulo compact operators. Hence $\op(E)/\ko(E)$ is spanned by the images of the four matrix units and (ii) follows from (i). The space has a two-summand decomposition. To exclude three summands, consider
\[
 \op(Y,E)/\ko(Y,E).
\]
It has dimension at most two, by applying the scalar-plus-compact hypothesis to both coordinates. If $P_1,P_2,P_3$ were the projections of a three-summand decomposition, each $P_i$ would have a noncompact column $A_i:Y\to E$, since two compact columns give a compact operator. Their classes are linearly independent. Indeed $P_jA_i=\delta_{ij}A_i$, so applying $P_j$ to a compact linear combination forces its $j$th coefficient to be zero. This contradicts the dimension bound. Apply Theorem~\ref{main}.
\end{proof}

The hypothesis on $Y$ is the scalar-plus-compact property in the reflexive setting of Argyros and Haydon's question \cite[Section~9.4]{AH}. Examples are reported in the formalization of Lin, Lei and Sheng \cite{LLS} and in the preprint of Wang and Zhu \cite{WZ}. Corollary~\ref{square} uses only the displayed structural assumptions on $Y$.

\section*{Use of artificial intelligence}
The author selected the research direction and requested the verification and comparison with earlier work. OpenAI's Codex made substantial contributions to the mathematical development, including the proof strategy, the counterexamples, the literature search, the Lean formalization and the preparation of both language versions.

\section*{Formalization}
A separate Lean~4 development proves the two equivalences with relative norm compactness and with attainment for a fixed functional, the finite tests, and the two minimum cardinalities. The corresponding statements are in \texttt{Sharpness.lean}. The conditional result for $Y\oplus_\infty Y$ is \texttt{separation\_on\_square} in \texttt{Square.lean}. Reflexivity is expressed by weak compactness of closed balls. The development uses Lean~4.33.1 and Mathlib. The cited constructions of particular spaces are external to it.


\clearpage

\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{.35em}
\bibitem{AH} S.~A. Argyros and R.~G. Haydon,
A hereditarily indecomposable $\mathcal L_\infty$-space that solves the scalar-plus-compact problem,
\emph{Acta Math.} \textbf{206} (2011), 1--54.
\doi{10.1007/s11511-011-0058-y}.

\bibitem{Ch} A. Chirv\u{a}situ,
(Quantum) discreteness, spectrum compactness and uniform continuity,
\emph{J. Noncommut. Geom.} \textbf{20} (2026), 69--94.
\doi{10.4171/JNCG/604}.

\bibitem{DG} A. Dobrick and J. Gl\"uck,
Uniform convergence of operator semigroups without time regularity,
\emph{J. Evol. Equ.} \textbf{21} (2021), 5101--5134.
\doi{10.1007/s00028-021-00745-8}.

\bibitem{EFHN} T. Eisner, B. Farkas, M. Haase and R. Nagel,
\emph{Operator Theoretic Aspects of Ergodic Theory}, Graduate Texts in Mathematics 272,
Springer, Cham, 2015, Chapter~16, 317--344.
\href{https://doi.org/10.1007/978-3-319-16898-2_16}{\texttt{doi:10.1007/978-3-319-16898-2\_16}}.

\bibitem{F} V. Ferenczi,
Hereditarily finitely decomposable Banach spaces,
\emph{Studia Math.} \textbf{123} (1997), 135--149.
\doi{10.4064/sm-123-2-135-149}.

\bibitem{KST} E. Kissin, V.~S. Shulman and Yu.~V. Turovskii,
From Lomonosov lemma to radical approach in joint spectral radius theory,
in \emph{The Mathematical Legacy of Victor Lomonosov: Operator Theory},
De Gruyter, Berlin, 2020, 205--230.
\doi{10.1515/9783110656756-015}.

\bibitem{K} E. Kopeck\'a,
When products of projections diverge,
\emph{J. Lond. Math. Soc.} (2) \textbf{102} (2020), 345--367.
\doi{10.1112/jlms.12322}.

\bibitem{L} M. Lin,
Reflexive Banach spaces with all power-bounded operators almost periodic,
2020. \href{https://arxiv.org/abs/2006.07850}{arXiv:2006.07850}.

\bibitem{LLS} Yongxi Lin, Yuhao Lei and Jiayuan Sheng,
A reflexive Banach space on which every bounded operator attains its norm,
Lean formalization, Palomar Registry, 2026.
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-15-000062&version=1}{PALOMAR-2026-12-15-000062, version~1}.

\bibitem{ST} V.~S. Shulman and Yu.~V. Turovskii,
Joint spectral radius, operator semigroups, and a problem of W. Wojty\'nski,
\emph{J. Funct. Anal.} \textbf{177} (2000), 383--441.
\doi{10.1006/jfan.2000.3640}.

\bibitem{WZ} P. Wang and Z. Zhu,
Reflexive Banach space with scalar-plus-compact property,
2026. \href{https://arxiv.org/abs/2612.20780v1}{arXiv:2612.20780v1}.

\bibitem{X} Z. Xiang,
An infinite-dimensional real Banach space on which every operator attains its norm,
2026. \href{https://hexagonmath.org/2612.03189v2}{Hexagon 2612.03189v2}.
\end{thebibliography}
\end{document}